\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The free state of semi-infinite and layered Ising models},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, semi-infinite, surface transition, layered couplings, random currents, Gibbs states, random-cluster model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\V}{\mathbb V}
\newcommand{\cH}{\mathcal H}
\newcommand{\cO}{\mathcal O}
\newcommand{\cT}{\mathcal T}
\newcommand{\1}{\mathbf 1}
\newcommand{\free}{\mathrm{f}}
\newcommand{\Eb}{\overline{E}}
\newcommand{\bk}[1]{\langle #1\rangle}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\not\leftrightarrow}
\newcommand{\bd}{\partial}
\newcommand{\Fl}{\mathfrak f}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{\bfseries The free state of semi-infinite\\ and layered Ising models}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25612029}}
\begin{document}
\maketitle
\begin{abstract}
We consider ferromagnetic nearest-neighbour Ising models on \(\Z^k\times\N\) and \(\Z^k\times\Z\), \(k\ge1\), whose couplings are positive and invariant under horizontal translations, but may depend on the height in any way. We assume that the horizontal couplings are bounded below at an unbounded set of heights, in both directions for \(\Z^k\times\Z\). We prove that the free state is the even mixture of the plus and the minus state. It follows that the even correlations, and in particular the energy densities, are continuous functions of the couplings. For the semi-infinite model with surface coupling \(J\) and bulk coupling \(K\) this includes all transition lines: the extraordinary transition in every dimension \(d\ge3\), and the surface, special and ordinary transitions, also for \(d=3\). In the rest of the phase diagram of this model the result is known or probably follows from known methods. For \(d\ge3\) we also prove that the magnetization is a continuous function of \(J\) and \(K\) across the extraordinary transition line. Its continuity at the surface transition, at the special transition and on a part of the ordinary transition line remains open for \(d=3\). For \(K\) below the bulk critical value we show that all horizontally invariant Gibbs states are mixtures of the plus and the minus state. The proof follows an argument with random currents by Raoufi, who proved the statement on the free state for invariant couplings on transitive amenable graphs. The new input is a recent uniqueness theorem for percolation processes that are invariant in all directions but one.
\end{abstract}

\section{Introduction}

At the surface of a ferromagnet the couplings can differ from those in the bulk. In three and more dimensions a strongly coupled surface orders at a temperature at which the bulk is still disordered, and the phase diagram has several transition lines that meet at a special point. In this paper we study the free state of such Ising models, and more generally of models whose couplings depend on the height. We show that it is the even mixture of the plus and the minus state, if the horizontal couplings are bounded below at an unbounded set of heights, in both directions for \(\Z^k\times\Z\). We found no earlier proof of this in the following cases:
\begin{itemize}\setlength{\itemsep}{1pt}
\item couplings that depend on the height, in any way that is allowed by this assumption;
\item the semi-infinite model on the extraordinary transition line, in all dimensions \(d\ge3\);
\item the semi-infinite model for \(d=3\) at the surface transition, at the special transition, and on the part of the ordinary transition line where the magnetization is not known to vanish.
\end{itemize}
In the other parts of the phase diagram of the semi-infinite model with \(d\ge3\) the statement is known or probably follows from known methods. Section~\ref{se:earlier} has the details, and also says which of the fundamental papers on this model we could not consult.

\subsection{Results}

Let \(k\ge1\), let \(\N=\{0,1,2,\dots\}\), and let \(\V\) be \(\Z^k\times\N\) or \(\Z^k\times\Z\) with nearest-neighbour edges. We put \(d=k+1\). The last coordinate of a vertex is its \emph{height}. An edge is horizontal if its ends have the same height, and vertical otherwise. For \(t\in\Z^k\) let \(|t|=\max_i|t_i|\), and let \(\tau_t\) be the translation by \((t,0)\). We consider the Ising model with spins \(\sigma_x=\pm1\), \(x\in\V\), and with couplings \(J_e\ge0\) on the edges. The formal Hamiltonian is \(-\sum_{e=xy}J_e\sigma_x\sigma_y\), and the inverse temperature is included in the couplings. There is no magnetic field. We assume the following.
\begin{enumerate}
\item[(H)] \(J_e>0\) for every edge \(e\), and \(J_{\tau_te}=J_e\) for all \(t\in\Z^k\). There are \(\delta>0\) and a set \(\cH\) of heights such that \(J_e\ge\delta\) for all horizontal edges with height in \(\cH\). The set \(\cH\) is unbounded above and, if \(\V=\Z^k\times\Z\), also unbounded below.
\end{enumerate}
So the couplings may change from layer to layer. Examples are the \emph{semi-infinite model}, where \(\V=\Z^k\times\N\), \(J_e=J\) for the edges in the bottom layer \(\Z^k\times\{0\}\) and \(J_e=K\) for all other edges; the model on \(\Z^d\) with a defect plane; and models with random layers as in the work of McCoy and Wu \cite{MW}, for almost every choice of the couplings, if these are positive, independent and identically distributed over the layers.

For \(A\subset\V\) finite let \(\sigma_A=\prod_{x\in A}\sigma_x\). Let \(\bk\cdot^\free\), \(\bk\cdot^+\) and \(\bk\cdot^-\) be the infinite-volume states with free, plus and minus boundary conditions.

\begin{theorem}\label{th:free}
Assume \textup{(H)}. Then
\[
 \bk\cdot^\free=\tfrac12\bigl(\bk\cdot^++\bk\cdot^-\bigr).
\]
Equivalently, \(\bk{\sigma_A}^\free=\bk{\sigma_A}^+\) for all finite \(A\subset\V\) with \(|A|\) even. The free and the wired random-cluster (FK-Ising) measures on \(\V\) with these couplings agree.
\end{theorem}

One consequence is that long-range order in the free state is the same as a positive magnetization in the plus state. For all \(x,y\in\V\)
\begin{equation}\label{eq:lro}
 \lim_{|t|\to\infty}\bk{\sigma_x\sigma_{\tau_ty}}^\free=\bk{\sigma_x}^+\bk{\sigma_y}^+ ,
\end{equation}
because the plus state is mixing. The lower bound on the horizontal couplings in (H) cannot be omitted. Section~\ref{se:sharp} has an example where the left side of \eqref{eq:lro} is \(0\) and the right side is positive.

The second consequence is continuity. We write \(\bk\cdot_J\) to show the dependence on the couplings.

\begin{theorem}\label{th:cont}
Let the couplings \(J=(J_e)\) satisfy \textup{(H)}, and let \(J^{(n)}\) be couplings with \(J^{(n)}_e\ge0\) and \(J^{(n)}_e\to J_e\) for every edge \(e\). Then for every finite \(A\subset\V\) with \(|A|\) even
\[
 \lim_{n\to\infty}\bk{\sigma_A}^\free_{J^{(n)}}=\lim_{n\to\infty}\bk{\sigma_A}^+_{J^{(n)}}=\bk{\sigma_A}^\free_J=\bk{\sigma_A}^+_J .
\]
\end{theorem}

The couplings \(J^{(n)}\) need not satisfy (H). In particular every energy density \(\bk{\sigma_x\sigma_y}\), \(xy\) an edge, is continuous at \(J\). Theorem~\ref{th:cont} says nothing about odd correlations. For these we have a weaker statement.

\begin{theorem}\label{th:mag}
Let \(J\) and \(J^{(n)}\to J\) be as in Theorem~\ref{th:cont}. Suppose that there are horizontally invariant couplings \(J'\ge0\) with \(\bk{\sigma_x}^+_{J'}>0\) for some \(x\), and with \(J^{(n)}_e\ge J'_e\) for all \(e\) and \(n\). Then \(\bk\cdot^+_{J^{(n)}}\to\bk\cdot^+_J\) weakly. In particular \(\bk{\sigma_x}^+_{J^{(n)}}\to\bk{\sigma_x}^+_J\) for all \(x\in\V\).
\end{theorem}

Finally we consider all horizontally invariant Gibbs states. Let \(K_c(d)\) be the critical coupling of the homogeneous nearest-neighbour model on \(\Z^d\).

\begin{theorem}\label{th:inv}
Assume \textup{(H)}, and suppose that there are \(K<K_c(d)\) and \(h_0\) such that \(J_e\le K\) for all edges \(e\) with an end at a height \(h\), \(|h|>h_0\). Then every horizontally invariant Gibbs state is of the form \(\lambda\bk\cdot^++(1-\lambda)\bk\cdot^-\) with \(\lambda\in[0,1]\).
\end{theorem}

Here the bulk is disordered, and all order comes from finitely many layers. In general one cannot expect such a statement. In \(\Z^k\times\Z\) with \(k\ge2\) and large constant couplings there are the Dobrushin states \cite{Do} with a horizontal interface, which are horizontally invariant and are not mixtures of \(\bk\cdot^+\) and \(\bk\cdot^-\).

\subsection{The semi-infinite model}\label{se:semi}

Consider the semi-infinite model with surface coupling \(J>0\) and bulk coupling \(K>0\). We write \(\bk\cdot_{J,K}\), and \(0\) for the vertex \((0,0)\) of the bottom layer. For \(d\ge3\) let
\[
 J_c(K)=\inf\{J\ge0:\ \bk{\sigma_0}^+_{J,K}>0\}\quad(0<K\le K_c(d)),\qquad J_{sp}=\lim_{K\uparrow K_c(d)}J_c(K).
\]
The function \(J_c\) is nonincreasing. The transitions of the model are located on the following sets. For the first three we use the notation of Ge, Li, Mei and Xia \cite{GLMX}. The surface transition is on \(L_1=\{(J_c(K),K):0<K<K_c(d)\}\), the special transition at \(P=(J_{sp},K_c(d))\), the ordinary transition on \(L_2=\{(J,K_c(d)):0<J<J_{sp}\}\), and the extraordinary transition on the line \(\{(J,K_c(d)):J>J_{sp}\}\), which we call \(L_3\). In \cite{GLMX} it is shown that \(J_c\) is continuous and strictly decreasing on \((0,K_c(d))\).

\begin{corollary}\label{co:semi}
Consider the semi-infinite model.
\begin{enumerate}
\item[\textup{(i)}] Let \(d\ge2\). For all \(J,K>0\) the free state is \(\frac12(\bk\cdot^+_{J,K}+\bk\cdot^-_{J,K})\). For \(|A|\) even, \((J,K)\mapsto\bk{\sigma_A}^\free_{J,K}=\bk{\sigma_A}^+_{J,K}\) is continuous on \((0,\infty)^2\).
\item[\textup{(ii)}] Let \(d\ge2\), \(\Lambda_L=\{1,\dots,L\}^k\times\{0,\dots,L\}\), and let \(Z^\#_L(J,K)\) be the partition function in \(\Lambda_L\) with boundary condition \(\#\in\{\free,+\}\). The limit
\[
 F(J,K)=\lim_{L\to\infty}L^{-k}\log\frac{Z_L^\#(J,K)}{Z^\#_L(K,K)}
\]
exists and is the same for \(\#=\free\) and \(\#=+\). It is differentiable in \(J\), and \(\partial_JF(J,K)=k\,\bk{\sigma_0\sigma_{x_1}}_{J,K}^+\) is continuous on \((0,\infty)^2\), where \(x_1=(1,0,\dots,0)\) is a neighbour of \(0\) in the bottom layer.
\item[\textup{(iii)}] Let \(d\ge3\). For every \(x\in\V\) the map \((J,K)\mapsto\bk{\sigma_x}^+_{J,K}\) is continuous at every point of \((0,\infty)^2\) that is not in \(L_1\cup\{P\}\cup L_2\). In particular the magnetization in every layer is continuous across the extraordinary transition \(L_3\). At a point of \(L_1\cup\{P\}\cup L_2\) it is continuous if and only if it is \(0\) there. This holds on the part \(J<J_c(K_c(d))\) of \(L_2\), which contains all \(J\le K_c(d)\).
\item[\textup{(iv)}] Let \(d\ge2\), \(0<K<K_c(d)\) and \(J>0\). Every horizontally invariant Gibbs state is a mixture of \(\bk\cdot^+_{J,K}\) and \(\bk\cdot^-_{J,K}\).
\end{enumerate}
\end{corollary}

By (ii) the density of the surface energy has no jump when the surface coupling is varied, neither at the surface transition nor elsewhere.

\emph{What this does not give.} At the surface transition it is expected that \(\bk{\sigma_0}^+_{J,K}\) tends to \(0\) as \(J\downarrow J_c(K)\). For \(d\ge4\), Ge, Li, Mei and Xia state that \(\bk{\sigma_x}^+=0\) for all \(x\) on \(L_1\cup\{P\}\cup L_2\), and that the magnetization is continuous there, by an adaptation of the argument of Aizenman, Duminil-Copin and Sidoravicius \cite{ADS} with an infrared bound in the \(d-1\) horizontal directions, and they omit the details. For \(d=3\) this is the first of their open problems. It concerns \(L_1\), \(P\) and the points of \(L_2\) with \(J\ge J_c(K_c(3))\). For \(J<J_c(K_c(3))\) the magnetization is \(0\) by the definition of \(J_c\), and \(K_c(3)<J_c(K_c(3))\le J_{sp}\) by \cite[(3.27)]{GLMX}. It is part of the problem to show that \(J_c(K_c(3))=J_{sp}\). Corollary~\ref{co:semi} does not solve this problem. On \(L_1\) it is known that \(\bk{\sigma_0\sigma_x}^\free\ge c_K(1+|x|)^{-(d-2)}\) for \(x\) in the bottom layer \cite[(1.12)]{GLMX}, but this does not decide whether the correlation tends to \(0\). By \eqref{eq:lro} the corollary only shows that the magnetization at such a point is positive if and only if the free state has long-range order there. Continuity of the even correlations alone does not imply continuity of the magnetization. In the Ising model on \(\Z\) with couplings \(\beta|x-y|^{-2}\) the free state is the even mixture of the plus and the minus state at every \(\beta\) \cite{Ra}, but the magnetization is discontinuous \cite{ACCN}.

\subsection{Earlier work and what is new}\label{se:earlier}

\emph{Homogeneous models.} Lebowitz \cite{Le} proved that for translation-invariant ferromagnetic models on \(\Z^d\) all translation-invariant Gibbs states are mixtures of the plus and the minus state if and only if the free and plus states have the same energy. He deduced that this holds except possibly at countably many temperatures. Bodineau \cite{Bo2} proved it at all temperatures except the critical one, for finite-range interactions. At the critical point of the nearest-neighbour model with \(d\ge3\) the Gibbs state is unique, see \cite{ADS} and the references there. Raoufi \cite{Ra} gave a proof with random currents at all temperatures and for all transitive amenable graphs. He deduced that the magnetization is continuous except possibly at the critical point, that the free energy is differentiable, and that the free and wired random-cluster measures agree. Theorem~\ref{th:mag}, Corollary~\ref{co:semi}(ii) and the last statement of Theorem~\ref{th:free} are the analogues of these three corollaries. In all these results the group of symmetries acts transitively on the vertices. The number of ends of the infinite clusters of double random currents, which has a role in \cite{Ra} and below, was studied further by Hansen and Klausen \cite{HK}.

Our proof of Theorem~\ref{th:free} follows \cite{Ra}. That proof uses that the infinite cluster of the currents is unique and has at most two ends, which on transitive amenable graphs follows from the argument of Burton and Keane \cite{BK}. In our setting the law of the currents is invariant only in \(k=d-1\) directions, and the usual count of branching points gives no contradiction. We use the theorem of \cite{U}, a recent preprint by the author, by which uniqueness still holds if the edges can be inserted with probabilities that are bounded below at an unbounded set of heights, and we extend its proof to the number of ends (Proposition~\ref{pr:perc}). We also replace one step of \cite{Ra}, on the bridges of the infinite cluster, by a short argument with extreme bridges (Lemma~\ref{le:bridges}).

\emph{The semi-infinite model.} The fundamental rigorous papers are those of Fr\"ohlich and Pfister \cite{FP1,FP2}, with further results by Pfister \cite{Pf} and by Pfister and Penrose \cite{PP}. We could not consult these four papers themselves. We know their results from later papers that quote them, among them \cite{GLMX,MS,Ma,Bo1}. According to these, the papers prove the existence of the surface free energy and its analyticity for suitable fields, the bounds \(K_c(d)\le J_c(K)\le K_c(d-1)\), and exponential decay below \(K_c(d)\) if the surface susceptibility is finite. They also characterize the uniqueness of the Gibbs state in terms of the difference of the surface free energies with plus and minus boundary conditions, if there is a boundary field, and show that the free and plus states agree in a positive magnetic field. In the papers that we could read we found no quotation of a result on the free state in the absence of a field. We therefore make no claim of priority over \cite{FP1,FP2,Pf,PP}.

Ge, Li, Mei and Xia \cite{GLMX} recently proved, for \(d\ge3\), exponential decay of correlations for \(K<K_c(d)\) and \(J<J_c(K)\), and exponential decay of the truncated correlations of the plus state for \(K<K_c(d)\), \(J>J_c(K)\) and for \(K>K_c(d)\), \(J>0\). In the first region the Gibbs state is unique, and (i) and (iv) of Corollary~\ref{co:semi} are contained in their results. In the other two regions they do not consider the free state or mixtures. It is likely that (i) can be derived there from their methods, for example from locally uniform exponential decay by the argument of \cite{Le}. For \(d\ge4\) they state, with the details omitted, that on \(L_1\cup\{P\}\cup L_2\) the Gibbs state is unique and that the expectations of all local functions are continuous there. This contains (i) and (iv) on these lines, and also the continuity of the magnetization that (iii) leaves open. For all \(d\ge3\) the magnetization is \(0\) on the part \(J<J_c(K_c(d))\) of \(L_2\), so the Gibbs state is unique there too. So for the semi-infinite model the content of Theorems~\ref{th:free} and~\ref{th:cont} that is not covered in this way concerns \(L_1\), \(P\) and the points of \(L_2\) with \(J\ge J_c(K_c(3))\), if there are any, for \(d=3\), and the extraordinary line \(L_3\) for all \(d\ge3\). For the continuity of the magnetization on \(L_3\), for (iv) if \(J>J_c(K)\), and for (iv) if \(J=J_c(K)\) and \(d=3\), we also found no earlier statement. All this is subject to the restriction above on the papers that we could not consult. The physical theory of the extraordinary transition is discussed in \cite{BD}.

For \(d=2\) the semi-infinite model was solved by McCoy and Wu and by Au-Yang, see the references in \cite{GLMX}. In half-planes the set of all pure states can be large even for homogeneous couplings \cite{ANS}. For half-spaces with a positive boundary field, equality of the free and plus states was used in \cite{Bo1} and in \cite{GPPS}.

\emph{Layered models.} We found no earlier version of Theorem~\ref{th:free} for couplings that depend on the height, except for the semi-infinite model as described above.

\section{Preliminaries}

For finite \(\Lambda\subset\V\) let \(E(\Lambda)\) be the set of the edges with both ends in \(\Lambda\), and \(\Eb(\Lambda)\) the set of the edges with at least one end in \(\Lambda\). Let \(\bk\cdot_\Lambda^\free\) be the Ising measure on \(\Lambda\) with the edges in \(E(\Lambda)\), and \(\bk\cdot_\Lambda^+\) the one with the edges in \(\Eb(\Lambda)\) and all spins outside \(\Lambda\) equal to \(+1\). By the inequalities of Griffiths, Kelly and Sherman (GKS) \cite{Gr,KS}, for every finite \(A\)
\begin{equation}\label{eq:gks}
 \bk{\sigma_A}^\free=\sup_\Lambda\bk{\sigma_A}^\free_\Lambda,\qquad \bk{\sigma_A}^+=\inf_\Lambda\bk{\sigma_A}^+_\Lambda,\qquad 0\le\bk{\sigma_A}^\free\le\bk{\sigma_A}^+,
\end{equation}
and all these quantities are nondecreasing in every coupling. Here \(\Lambda\) runs over the finite sets that contain \(A\), and the supremum and the infimum are limits as \(\Lambda\uparrow\V\). Both states are horizontally invariant if the couplings are. The plus state is an extremal Gibbs state, so it is mixing under horizontal translations: \(\bk{f\cdot g\circ\tau_t}^+\to\bk f^+\bk g^+\) as \(|t|\to\infty\) for bounded measurable \(f\) and \(g\). In the free state \(\bk{\sigma_A}^\free=0\) if \(|A|\) is odd. We write \(B_m=\{(x,h)\in\V:|x_i|\le m\text{ for all }i,\ |h|\le m\}\). For a graph whose vertex set contains \(B_m\), \(x\conn\bd B_m\) means that \(x\in B_m\) is connected inside \(B_m\) to a vertex of \(B_m\) that has a neighbour in \(\V\setminus B_m\).

In this section we assume that all \(J_e\ge0\) are horizontally invariant. When (H) is needed we say so.

\subsection{The random-cluster representation}

Let \(p_e=1-e^{-2J_e}\). For finite \(\Lambda\) let \(\phi^0_\Lambda\) be the random-cluster measure on \(\{0,1\}^{E(\Lambda)}\) with cluster weight \(2\), so that \(\phi^0_\Lambda(\omega)\) is proportional to \(2^{\#\text{clusters}}\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}\). Let \(\phi^1_\Lambda\) be the measure on \(\{0,1\}^{\Eb(\Lambda)}\) defined in the same way after all vertices outside \(\Lambda\) are identified to one vertex. An edge with \(\omega_e=1\) is open. We use the following standard facts \cite{Gri}. These measures are positively associated. As \(\Lambda\uparrow\V\) they converge weakly to measures \(\phi^0\) and \(\phi^1\), and for increasing local events \(\phi^0_\Lambda(A)\uparrow\phi^0(A)\) and \(\phi^1_\Lambda(A)\downarrow\phi^1(A)\). So \(\phi^0\le\phi^1\) stochastically. Given the configuration outside \(\Eb(\Lambda)\), the conditional law under \(\phi^1\) on \(\Eb(\Lambda)\) is dominated by \(\phi^1_\Lambda\). Given the configuration outside \(E(\Lambda)\), the conditional law under \(\phi^0\) on \(E(\Lambda)\) dominates \(\phi^0_\Lambda\). Finally, under \(\phi^0\) and \(\phi^1\) every edge \(e\) is open with conditional probability at least \(p_e/(2-p_e)=\tanh J_e\), given all other edges.

For finite \(A\subset\V\) let \(F_A\) be the event that every cluster contains an even number of points of \(A\), and let \(G_A\) be the event that every finite cluster contains an even number of points of \(A\).

\begin{lemma}\label{le:fk}
\begin{enumerate}
\item[\textup{(i)}] \(\bk{\sigma_A}^\free=\phi^0(F_A)\) if \(|A|\) is even, and \(\bk{\sigma_A}^+=\phi^1(G_A)\) for all finite \(A\). In particular \(\bk{\sigma_x}^+=\phi^1(x\conn\infty)\).
\item[\textup{(ii)}] \(\phi^0\) and \(\phi^1\) are mixing under the translations \(\tau_t\): \(\phi(A\cap\tau_tB)\to\phi(A)\phi(B)\) as \(|t|\to\infty\) for all events \(A,B\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By the coupling of Edwards and Sokal \cite{ES}, \(\bk{\sigma_A}^\free_\Lambda=\phi^0_\Lambda(F_A)\), and \(\bk{\sigma_A}^+_\Lambda\) is the probability under \(\phi^1_\Lambda\) of the event \(G_A^\Lambda\) that every cluster which does not contain the outer vertex contains an even number of points of \(A\). The event \(F_A\) is increasing. Let \(F_A^m\) be the same event for the clusters formed by the open edges in \(E(B_m)\). Then \(F_A^m\uparrow F_A\), since \(A\) is finite. So \(\liminf_\Lambda\phi^0_\Lambda(F_A)\ge\lim_\Lambda\phi^0_\Lambda(F^m_A)=\phi^0(F_A^m)\to\phi^0(F_A)\) as \(m\to\infty\). Since \(\phi_\Lambda^0\), extended by closed edges, is dominated by \(\phi^0\), also \(\phi^0_\Lambda(F_A)\le\phi^0(F_A)\). For the second formula let \(G^m_A\) be the event that every cluster of the open edges in \(\Eb(B_m)\) that contains no vertex outside \(B_m\) contains an even number of points of \(A\). It is increasing and local, and it decreases to \(G_A\) as \(m\to\infty\). For \(\Lambda\supset B_m\) we have \(G_A^\Lambda\subset G_A^m\), so \(\limsup_\Lambda\phi^1_\Lambda(G^\Lambda_A)\le\phi^1(G^m_A)\to\phi^1(G_A)\). On the other hand \(\phi^1_\Lambda(G_A^\Lambda)\ge\phi^1(G_A^\Lambda)\ge\phi^1(G_A)\).

(ii) Every local function is a linear combination of indicators of increasing local events, and every event can be approximated in probability by local events. So it is enough to consider increasing local \(A,B\). Let \(\Lambda\) be such that \(A\) depends on the edges in \(E(\Lambda)\). If \(|t|\) is large, then \(\tau_tB\) depends only on edges outside \(\Eb(\Lambda)\). So \(\phi^1(A)\phi^1(B)\le\phi^1(A\cap\tau_tB)\le\phi^1_\Lambda(A)\phi^1(B)\), and we let \(|t|\to\infty\) and then \(\Lambda\uparrow\V\). For \(\phi^0\) we use the complements, which are decreasing events, and \(\phi^0(A^c)\phi^0(B^c)\le\phi^0(A^c\cap\tau_tB^c)\le\phi_\Lambda^0(A^c)\phi^0(B^c)\).
\end{proof}

\subsection{Percolation with invariance in all directions but one}

\begin{proposition}\label{pr:perc}
Consider a bond percolation process on \(\V\) whose law is invariant under all \(\tau_t\). Suppose that every edge \(e\) is open with conditional probability at least \(c_e>0\), given all other edges, and that \(\inf c_e>0\), where the infimum is over the horizontal edges with height in a set \(\cH\) as in \textup{(H)}. Then almost surely there is at most one infinite cluster. If there is one, it has at most two ends: for every finite \(F\subset\V\) the cluster has at most two infinite components after the vertices of \(F\) are removed.
\end{proposition}

The first statement is \cite[Theorem~1]{U}, where the hypotheses are verified by (1) there. The second one follows from the proof in \cite{U} with little change. Since it is not stated there, we give a proof in the appendix.

Under (H), Proposition~\ref{pr:perc} applies to \(\phi^0\) and \(\phi^1\), because \(\tanh J_e\ge\tanh\delta\) for the horizontal edges with height in \(\cH\).

\subsection{Random currents}

A current on a finite or infinite set \(E\) of edges is a function \(n:E\to\N\). We regard it as a multigraph in which the edge \(e\) occurs \(n_e\) times, and its clusters are the connected components of this multigraph. The number of edges of the multigraph at a vertex \(x\) is \(\sum_{e\ni x}n_e\). If \(E\) is finite let \(w(n)=\prod_{e\in E}J_e^{n_e}/n_e!\). For finite \(\Lambda\) we consider currents on \(E(\Lambda)\) (free) and on \(\Eb(\Lambda)\) (plus). In the second case all vertices outside \(\Lambda\) are identified to one vertex \(g\). The set of sources \(\bd n\) is the set of the \(x\in\Lambda\) with an odd number of edges. For \(A\subset\Lambda\) with \(|A|\) even we write \(Z^\#_\Lambda(A)=\sum_{\bd n=A}w(n)\), with \(\#=\free\) or \(\#=+\). Then \cite{Ai}
\begin{equation}\label{eq:corr}
 \bk{\sigma_A}^\#_\Lambda=\frac{Z_\Lambda^\#(A)}{Z_\Lambda^\#(\emptyset)} .
\end{equation}
The switching lemma \cite{GHS,Ai} says that for all functions \(f\ge0\) of the sum of two currents, all \(x,y\in\Lambda\) and all \(A\subset\Lambda\) with \(|A|\) even
\begin{equation}\label{eq:switch}
 \sum_{\substack{\bd n_1=A\\ \bd n_2=\{x,y\}}}w(n_1)w(n_2)f(n_1+n_2)=\sum_{\substack{\bd n_1=A\triangle\{x,y\}\\ \bd n_2=\emptyset}}w(n_1)w(n_2)f(n_1+n_2)\,\1\{x\conn y\text{ in }\Lambda\text{ in }n_1+n_2\}.
\end{equation}
Here \(n_1\) is a plus current and \(n_2\) is a free current on \(\Lambda\), and ``in \(\Lambda\)'' means that only edges in \(E(\Lambda)\) are used. Let \(P^\#_\Lambda\) be the probability measure on sourceless currents with weights \(w(n)/Z_\Lambda^\#(\emptyset)\).

\begin{lemma}\label{le:cur}
\begin{enumerate}
\item[\textup{(i)}] As \(\Lambda\uparrow\V\), the measures \(P^\free_\Lambda\) and \(P^+_\Lambda\) converge weakly to horizontally invariant probability measures \(P^\free\) and \(P^+\) on the currents on all edges of \(\V\).
\item[\textup{(ii)}] Let \(P^{\free,+}\) be the law of \(n_1+n_2\), where \(n_1\) and \(n_2\) are independent with laws \(P^+\) and \(P^\free\). Under \(P^\free\), \(P^+\) and \(P^{\free,+}\), every edge \(e\) satisfies \(n_e>0\) with conditional probability at least \(J_e^2/(2+J_e^2)\), given the values of \(n\) on all other edges.
\item[\textup{(iii)}] Under \textup{(H)}, \(P^\free\), \(P^+\) and \(P^{\free,+}\) are mixing under the translations \(\tau_t\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let \(E\subset E(\Lambda)\), and let \(m\) be a current on \(E\) with sources \(\bd m\). We expand \(\exp(J_e\sigma_e)\), \(\sigma_{e}=\sigma_x\sigma_y\) for \(e=xy\), into its power series for all \(e\notin E\). This gives
\begin{equation}\label{eq:local}
 P^\#_\Lambda(n=m\text{ on }E)=\bk{f_m}^\#_\Lambda,\qquad f_m=w(m)\,\sigma_{\bd m}\prod_{e\in E}e^{-J_e\sigma_e}.
\end{equation}
The function \(f_m\) is local and even under the global spin flip, so the right side converges. We have \(\sum_mf_m=1\), and the sum converges uniformly in \(\sigma\), so the limits define probability measures. They are horizontally invariant since the states are.

(ii) The function \(f_m\) depends on \(m_e\) only through the factor \(J_e^{m_e}/m_e!\) and the parity of \(m_e\). So \(P^\#(n_e=2,\ n=m\text{ on }E)=\frac12J_e^2P^\#(n_e=0,\ n=m\text{ on }E)\) for finite \(E\not\ni e\). Hence the conditional probability \(q\) of \(n_e=0\) satisfies \(1-q\ge\frac12J_e^2q\), and this is the claim for \(P^\free\) and \(P^+\). For the sum \(n_1+n_2\) we condition on both currents on all other edges and use the bound for \(n_1\).

(iii) By \eqref{eq:local}, for finite \(E,E'\) and large \(|t|\) the probability of \(\{n=m\text{ on }E\}\cap\tau_t\{n=m'\text{ on }E'\}\) is \(\bk{f_m\cdot(f_{m'}\text{ translated by }t)}^\#\). For \(P^+\) the claim follows since the plus state is mixing. For \(P^\free\) it is enough to show that
\begin{equation}\label{eq:mixf}
 \lim_{|t|\to\infty}\bk{\sigma_A\sigma_{\tau_tB}}^\free=\bk{\sigma_A}^\free\bk{\sigma_B}^\free\qquad(|A|,|B|\text{ even}).
\end{equation}
By Lemma~\ref{le:fk}(i) the left side is the limit of \(\phi^0(F_{A\cup\tau_tB})\). Clearly \(F_A\cap F_{\tau_tB}\subset F_{A\cup\tau_tB}\). Suppose that \(F_{A\cup\tau_tB}\) occurs and \(F_A\) or \(F_{\tau_tB}\) does not. Then there are clusters that contain an odd number of points of \(A\) and an odd number of points of \(\tau_tB\). Since \(|A|\) is even, there are at least two of them, and by Proposition~\ref{pr:perc} at least one of them is finite. The probability that a finite cluster meets both \(A\) and \(\tau_tB\) tends to \(0\). So \eqref{eq:mixf} follows from Lemma~\ref{le:fk}(ii). A product of two mixing measures is mixing, and so is its image under \((n_1,n_2)\mapsto n_1+n_2\).
\end{proof}

By Lemma~\ref{le:cur}(ii) and since \(J_e\ge\delta\) for horizontal edges with height in \(\cH\), under (H) Proposition~\ref{pr:perc} applies to the edges with \(n_e>0\) under \(P^\free\), \(P^+\) and \(P^{\free,+}\).

For \(x\in\V\) let \(\pi(x)=\phi^0(x\conn\infty)\). By the same argument as for \eqref{eq:mixf}, under (H)
\begin{equation}\label{eq:pi}
 \lim_{|t|\to\infty}\bk{\sigma_x\sigma_{\tau_ty}}^\free=\lim_{|t|\to\infty}\phi^0(x\conn\tau_ty)=\pi(x)\pi(y).
\end{equation}
Indeed \(\phi^0(x\conn\infty,\tau_ty\conn\infty)\le\phi^0(x\conn\tau_ty)\) by uniqueness, and the difference is at most the probability that \(x\) and \(\tau_ty\) are in the same finite cluster. Since all edges can be opened with positive conditional probability, either \(\pi(x)>0\) for all \(x\), or \(\pi(x)=0\) for all \(x\).

\section{The energy of the free state}\label{se:energy}

In this section we prove the following proposition. We follow \cite[Section~3]{Ra}.

\begin{proposition}\label{pr:edges}
Assume \textup{(H)}. Then \(\bk{\sigma_x\sigma_y}^\free=\bk{\sigma_x\sigma_y}^+\) for every edge \(xy\).
\end{proposition}

Until the end of the section we assume (H) and that the proposition is false, so that there is an edge \(e=xy\) with
\begin{equation}\label{eq:contra}
 \bk{\sigma_x\sigma_y}^+>\bk{\sigma_x\sigma_y}^\free .
\end{equation}
For a current \(n\) on \(\V\) let \(U(n)\) be the set of the edges \(e=xy\) with \(n_e=1\) such that, after \(n_e\) is changed to \(0\), \(x\) and \(y\) are in different infinite clusters. We call the elements of \(U(n)\) \emph{bridges}. If \(e\) is a bridge and \(C\) is its cluster, then \(C-e\), the graph \(C\) without the edge \(e\), has two components, which are infinite and are called the sides of \(e\).

\begin{lemma}\label{le:exist}
If \(e\) satisfies \eqref{eq:contra}, then \(P^+(e\in U)>0\) and \(P^{\free,+}(e\in U)>0\).
\end{lemma}
\begin{proof}
Let \(\Lambda\ni x,y\). By \eqref{eq:corr}, and by \eqref{eq:switch} with \(A=\emptyset\) and \(f=1\),
\[
 \bk{\sigma_x\sigma_y}^+_\Lambda-\bk{\sigma_x\sigma_y}^\free_\Lambda=\frac1{Z^+_\Lambda(\emptyset)Z^\free_\Lambda(\emptyset)}\sum_{\substack{\bd n_1=\{x,y\}\\ \bd n_2=\emptyset}}w(n_1)w(n_2)\,\1\{x\nconn y\text{ in }\Lambda\text{ in }n_1+n_2\}.
\]
Consider a pair \((n_1,n_2)\) that contributes to the sum. Then \(n_{1,e}=n_{2,e}=0\). The only vertices with an odd number of edges in \(n_1\) are \(x\) and \(y\), so they are in the same cluster of \(n_1\). Since they are not connected in \(\Lambda\), every path between them passes through \(g\). So \(x\) and \(y\) are both connected to \(g\) in \(n_1\), by paths that use only edges in \(\Eb(\Lambda)\) and reach \(g\) with their last step. Let \(n_1'\) be the current \(n_1\) with \(n_{1,e}'=1\). Then \(\bd n_1'=\emptyset\) and \(w(n_1')=J_ew(n_1)\). So
\begin{equation}\label{eq:Afin}
 (P_\Lambda^+\otimes P_\Lambda^\free)(n_1+n_2\in A^\Lambda)\ \ge\ J_e\bigl(\bk{\sigma_x\sigma_y}^+_\Lambda-\bk{\sigma_x\sigma_y}^\free_\Lambda\bigr),
\end{equation}
where \(A^\Lambda\) is the event that \(n_e=1\) and that, after \(n_e\) is changed to \(0\), \(x\) and \(y\) are connected to \(g\) and are not connected to each other in \(\Lambda\). For \(B_m\subset\Lambda\) with \(x,y\in B_m\) let \(A^m\) be the event that \(n_e=1\) and that, after \(n_e\) is changed to \(0\), \(x\conn\bd B_m\), \(y\conn\bd B_m\) and \(x\nconn y\) in \(B_m\). Then \(A^\Lambda\subset A^m\), and \(A^m\) is local. We let \(\Lambda\uparrow\V\) in \eqref{eq:Afin} and then \(m\to\infty\). Since \(A^m\) decreases to \(\{e\in U\}\), we get \(P^{\free,+}(e\in U)\ge J_e(\bk{\sigma_x\sigma_y}^+-\bk{\sigma_x\sigma_y}^\free)>0\).

For \(P^+\) we note that if \(x\nconn y\) in \(\Lambda\) in \(n_1+n_2\), then also in \(n_1\). So the difference above is at most \(Z_\Lambda^+(\emptyset)^{-1}\sum_{\bd n_1=\{x,y\}}w(n_1)\1\{x\nconn y\text{ in }\Lambda\text{ in }n_1\}\), and we continue in the same way with \(n_1\) alone.
\end{proof}

For a current \(n\) and \(x\ne y\) let \(\Fl(x,y,n)\) be the maximal number of edge-disjoint paths from \(x\) to \(y\) in the multigraph \(n\), and let \(\Fl(x,\infty,n)\) be the maximal number of edge-disjoint infinite self-avoiding paths that start at \(x\).

\begin{lemma}\label{le:bridges}
Let \(P\) be \(P^+\) or \(P^{\free,+}\). Then \(P\)-almost surely \(U(n)\ne\emptyset\), and every infinite self-avoiding path in \(n\) contains an element of \(U(n)\). Moreover, for every \(x\in\V\),
\[
 \textup{(i)}\ \lim_{y\to\infty}P\bigl(\Fl(x,y,n)\ge2\bigr)=0,\qquad\qquad \textup{(ii)}\ P\bigl(\Fl(x,\infty,n)\ge3\bigr)=0 .
\]
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95]
 \draw[ink,line width=0.9pt] (-0.9,0) .. controls (-0.5,0.35) .. (0,0.1);
 \draw[ink,line width=0.9pt,dashed] (-1.7,0)--(-0.9,0);
 \foreach \x in {0.7,3.2,5.7,8.2}{
   \draw[ink,line width=0.9pt,fill=ink!8] (\x,0.1) ellipse (0.72 and 0.5);
   \draw[ink,line width=0.7pt] (\x-0.4,0.1) .. controls (\x-0.1,0.5) and (\x+0.1,-0.2) .. (\x+0.4,0.15);
 }
 \foreach \x in {1.42,3.92,6.42}{ \draw[minusc,line width=1.7pt] (\x,0.1)--(\x+1.06,0.1); }
 \draw[ink,line width=0.9pt] (8.9,0.1) .. controls (9.3,-0.2) .. (9.8,0);
 \draw[ink,line width=0.9pt,dashed] (9.8,0)--(10.6,0);
 \fill (2.48,0.1) circle (1.7pt); \node[below] at (2.5,0.02) {\small\(x\)};
 \fill (1.42,0.1) circle (1.7pt); \node[below] at (1.42,0.02) {\small\(x'\)};
 \fill (6.42,0.1) circle (1.7pt); \node[below] at (6.44,0.02) {\small\(y\)};
 \fill (7.48,0.1) circle (1.7pt); \node[below] at (7.5,0.02) {\small\(y'\)};
\end{tikzpicture}
\caption{The infinite cluster under the assumption \eqref{eq:contra}. It has two ends, and infinitely many bridges (red) separate them. The part between two bridges \(xx'\) and \(yy'\) is finite. There are at least two edge-disjoint connections only between vertices that no bridge separates, so not between distant vertices. The proof ends with a contradiction to this picture.}
\label{fi:chain}
\end{figure}

\begin{proof}
By Lemma~\ref{le:exist} and ergodicity \(U(n)\ne\emptyset\) almost surely. By Proposition~\ref{pr:perc} we may assume that there is exactly one infinite cluster \(C\), and that it has at most two ends. Then if finitely many edges are removed from \(C\), at most two infinite components remain. Indeed, an infinite component still has an infinite component after the ends of these edges are removed, since all degrees are finite.

Let \(S(n)\) be the set of the \(e\in U(n)\) such that all other elements of \(U(n)\) are in the same side of \(e\). We claim that \(|S(n)|\le2\). Suppose that \(e_1,e_2,e_3\in S(n)\) are different, and let \(W_i\) be a side of \(e_i\) that does not contain the other two bridges. Then \(W_i\) is an infinite component of \(C-\{e_1,e_2,e_3\}\). The only one of the three bridges with an end in \(W_i\) is \(e_i\), so \(W_1,W_2,W_3\) are different. This is a contradiction.

Since \(P\) is horizontally invariant, \(P(\tau_te\in S)\) does not depend on \(t\), and \(\sum_tP(\tau_te\in S)\le\E|S|\le2\). So \(P(e\in S)=0\) for every edge \(e\), and \(S(n)=\emptyset\) almost surely.

Now suppose that \(n\) contains an infinite self-avoiding path \(R\) without elements of \(U(n)\), and that \(U(n)\ne\emptyset\). We show that \(S(n)\ne\emptyset\). The path \(R\) is contained in \(C\). For \(e\in U(n)\) the path \(R\) is contained in one side of \(e\). Let \(W(e)\) be the other side. Let \(e,e'\in U(n)\) be different. Then \(C-\{e,e'\}\) has three components: a side of \(e\) that does not contain \(e'\), a side of \(e'\) that does not contain \(e\), and a middle component, which is attached to both. The first two are infinite, so the middle component is finite and does not contain \(R\). If \(R\) is in the first one, then \(e'\) is in \(W(e)\), \(e\) is not in \(W(e')\), and \(W(e')\subsetneq W(e)\). In this case we write \(e\prec e'\). In the other case \(e'\prec e\). So \(\prec\) is a total order on \(U(n)\), with \(e\prec e'\) if and only if \(W(e')\subsetneq W(e)\). Fix \(e_0\in U(n)\) and a finite path \(Q\) in \(C\) from a vertex of \(R\) to an end of \(e_0\) in \(W(e_0)\). If \(e\prec e_0\), then \(e_0\) is in \(W(e)\), so \(Q\) contains \(e\). Hence \(e_0\) has only finitely many predecessors, and there is a smallest element \(e_*\) of \(U(n)\). All other elements of \(U(n)\) are in \(W(e_*)\), so \(e_*\in S(n)\). Since \(S(n)=\emptyset\) almost surely, such a path \(R\) almost surely does not exist.

(i) Suppose that \(\Fl(x,y,n)\ge2\). A self-avoiding path from \(x\) to \(y\) contains no bridge, since if it contains \(e\in U(n)\), then \(x\) and \(y\) are in different sides of \(e\), every path from \(x\) to \(y\) uses \(e\), and \(\Fl(x,y,n)\le1\) because \(n_e=1\). So \(y\) is in the cluster of \(x\) in the graph that we get from \(n\) by removing all bridges. Almost surely this graph contains no infinite self-avoiding path, so its clusters are finite. Hence almost surely \(\Fl(x,y,n)\ge2\) for only finitely many \(y\), and (i) follows by dominated convergence.

(ii) Suppose that there are three edge-disjoint infinite self-avoiding paths \(R_1,R_2,R_3\) from \(x\). Almost surely every \(R_i\) contains a bridge \(e_i\). Since \(n_{e_i}=1\), \(e_1,e_2,e_3\) are different and \(R_j\) does not contain \(e_i\) for \(j\ne i\). Let \(W_i\) be the side of \(e_i\) that does not contain \(x\). For \(j\ne i\) the path \(R_j\) starts at \(x\) and does not use \(e_i\), so it does not meet \(W_i\), and \(e_j\) is not in \(W_i\). As above, \(W_1,W_2,W_3\) are different infinite components of \(C-\{e_1,e_2,e_3\}\), a contradiction.
\end{proof}

\begin{lemma}\label{le:far}
There are vertices \(x,y_0\in\V\), a constant \(c_1>0\) and an infinite set \(T\subset\Z^k\) such that for every \(t\in T\) and \(y=\tau_ty_0\) there is an \(m\) with
\[
 \sum_{\bd n=\{x,y\}}w(n)\,\1\{x\conn y\text{ in }B_m\}\ \ge\ c_1Z_\Lambda^+(\emptyset)
\]
for all sufficiently large \(\Lambda\). The sum is over the currents on \(\Eb(\Lambda)\).
\end{lemma}
\begin{proof}
By Lemma~\ref{le:bridges} there is an \(R\) such that \(P^+(U\cap E(B_R)\ne\emptyset)\ge\frac34\). Let \(|t|>4R+4\). By invariance \(U\) contains an edge of \(E(B_R)\) and an edge of \(\tau_tE(B_R)\) with probability at least \(\frac12\). If \(e\) and \(e'\) are such edges, then, as in the proof of Lemma~\ref{le:bridges}, \(C-\{e,e'\}\) has two infinite components and a finite middle component, which contains one end of \(e\) and one end of \(e'\). So we can choose \(e=xx'\in E(B_R)\) and \(e'=yy'\in\tau_tE(B_R)\), depending on \(t\), such that with probability at least \(c_2=1/(8|E(B_R)|^2)\) under \(P^+\) both are bridges and the middle component contains \(x\) and \(y\) (Figure~\ref{fi:chain}). Then the following event \(D_m\) occurs for some \(m\) with \(e,e'\in E(B_m)\): \(n_e=n_{e'}=1\), and after \(n_e\) and \(n_{e'}\) are changed to \(0\) the cluster of \(x\) is contained in \(B_{m-1}\) and contains \(y\), but neither \(x'\) nor \(y'\). The events \(D_m\) are increasing in \(m\) and local. So there is an \(m\) with \(P_\Lambda^+(D_m)\ge c_2/2\) for all large \(\Lambda\).

Let \(n'\) be the current \(n\) with \(n_e\) and \(n_{e'}\) changed from \(1\) to \(0\). If \(\bd n=\emptyset\), then \(\bd n'=\{x,x',y,y'\}\), and \(w(n)=J_eJ_{e'}w(n')\). The four vertices are different. For a current \(n'\) let \(\mathcal C\) be the cluster of \(x\), and let \(D'_m\) be the event that \(\mathcal C\) is contained in \(B_{m-1}\) and contains \(y\), but neither \(x'\) nor \(y'\). We get
\begin{equation}\label{eq:four}
 \sum_{\bd n'=\{x,x',y,y'\}}w(n')\1_{D'_m}(n')\ \ge\ \frac{c_2}{2J_eJ_{e'}}\,Z_\Lambda^+(\emptyset).
\end{equation}
We fix the vertex set \(W\) of \(\mathcal C\) and the values of \(n'\) on \(E(W)\). On \(D'_m\) we have \(x,y\in W\), \(x',y'\notin W\) and \(g\notin W\). The current \(n'\) vanishes on the edges between \(W\) and its complement, and the rest is a current \(n''\) on the edges of \(\Eb(\Lambda)\) with no end in \(W\). Its sources are \(\{x',y'\}\), and the sources of the first part are \(\{x,y\}\). By \eqref{eq:corr} for the graph without \(W\) the sum of \(w(n'')\) over the currents with sources \(\{x',y'\}\) is a correlation, which is at most \(1\), times the sum over the sourceless ones. So the left side of \eqref{eq:four} does not decrease if we replace \(\bd n'=\{x,x',y,y'\}\) by \(\bd n'=\{x,y\}\). Since \(D'_m\subset\{x\conn y\text{ in }B_m\}\), the inequality of the lemma holds with \(c_1=c_2/(2\max_{f\in E(B_R)}J_f^2)\), which does not depend on \(t\). Here we used that \(J_{e'}=J_{\tau_{-t}e'}\). Finally, \(x\in B_R\) and \(\tau_{-t}y\in B_R\) for all these \(t\), so there is a pair \((x,y_0)\) that occurs for infinitely many \(t\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:edges}]
We distinguish three cases, which cover all possibilities.

\emph{Case 1: \(\pi=0\).} By \eqref{eq:switch} with \(A=\{x,y\}\) and \(f=1\), and by \eqref{eq:corr}, the probability of \(x\conn y\) in \(\Lambda\) under \(P_\Lambda^+\otimes P^\free_\Lambda\) is \(\bk{\sigma_x\sigma_y}^+_\Lambda\bk{\sigma_x\sigma_y}_\Lambda^\free\). We apply this to the local events \(x\conn y\) in \(B_m\), let \(\Lambda\uparrow\V\) and then \(m\to\infty\), and get \(P^{\free,+}(x\conn y)\le\bk{\sigma_x\sigma_y}^\free\). By \eqref{eq:pi} this tends to \(0\) if \(y=\tau_ty_0\) with fixed \(y_0\) and \(|t|\to\infty\). By Lemma~\ref{le:bridges} there is an infinite cluster under \(P^{\free,+}\) almost surely, and it is unique. We choose \(R\) such that it meets \(B_R\) with probability at least \(\frac34\). Then with probability at least \(\frac12\) a vertex of \(B_R\) is connected to a vertex of \(\tau_tB_R\). For large \(|t|\) this is a contradiction.

\emph{Case 2: with positive probability there is an infinite cluster under \(P^\free\).} Since by Lemma~\ref{le:cur}(ii) finitely many edges can be opened with positive conditional probability, \(P^\free(x\conn\infty)>0\) for every \(x\). Let \(e=xy\) satisfy \eqref{eq:contra}. If \(e\in U(n_1)\), then \(\Fl(x,\infty,n_1)\ge2\), because one infinite self-avoiding path from \(x\) stays in the side of \(e\) that contains \(x\), and another one starts with \(e\) and stays in the other side after that. If also \(x\conn\infty\) in \(n_2\), then \(\Fl(x,\infty,n_1+n_2)\ge3\). So by independence and Lemma~\ref{le:exist}
\[
 P^{\free,+}\bigl(\Fl(x,\infty,n)\ge3\bigr)\ge P^+(e\in U)\,P^\free(x\conn\infty)>0 .
\]
This contradicts Lemma~\ref{le:bridges}(ii).

\emph{Case 3: \(\pi>0\), and there is no infinite cluster under \(P^\free\) almost surely.} Let \(x\), \(y_0\), \(c_1\) and \(T\) be as in Lemma~\ref{le:far}, and let \(c_3=\frac14\pi(x)\pi(y_0)>0\). By \eqref{eq:pi} we have \(\bk{\sigma_x\sigma_y}^\free\ge3c_3\) for \(y=\tau_ty_0\) and all but finitely many \(t\in T\). Fix such a \(t\). We claim that there is an \(m\) such that for all sufficiently large \(\Lambda\)
\begin{equation}\label{eq:free2}
 \sum_{\bd n=\{x,y\}}w(n)\,\1\{x\conn y\text{ in }B_m\}\ \ge\ c_3Z^\free_\Lambda(\emptyset),
\end{equation}
where the sum is over currents on \(E(\Lambda)\). If \(\bd n=\{x,y\}\), then \(x\conn y\), and either \(x\conn y\) in \(B_m\) or \(x\conn\bd B_m\). By \eqref{eq:corr} it is therefore enough to show that
\begin{equation}\label{eq:K}
 \sum_{\bd n=\{x,y\}}w(n)\1\{x\conn\bd B_m\}\le M\sum_{\bd n=\emptyset}w(n)\1\{x\conn\bd B_m\}
\end{equation}
with a constant \(M\) that does not depend on \(m\) and \(\Lambda\). Then the left side is at most \(M\,P^\free_\Lambda(x\conn\bd B_m)Z^\free_\Lambda(\emptyset)\). We have \(P^\free_\Lambda(x\conn\bd B_m)\to P^\free(x\conn\bd B_m)\) as \(\Lambda\uparrow\V\), and this tends to \(P^\free(x\conn\infty)=0\) as \(m\to\infty\).

To prove \eqref{eq:K} we fix a self-avoiding path \(\gamma\) from \(x\) to \(y\), and we take \(m\) so large that \(\gamma\) is in \(B_m\). For a current \(n\) let \(\hat n\) be its restriction to the edges that are not in \(\gamma\), and let \(\1_F(\hat n)\) be the indicator of the event that \(x\conn\bd B_m\) if all edges of \(\gamma\) are added to \(\hat n\). Then \(\1\{x\conn\bd B_m\}\le\1_F(\hat n)\), with equality if \(n>0\) on \(\gamma\). For given \(\hat n\) there is exactly one choice of the parities of \(n\) on \(\gamma\) for which \(\bd n=\{x,y\}\), if there is any, and the opposite parities on all edges of \(\gamma\) give \(\bd n=\emptyset\). For an edge \(f\) of \(\gamma\) the sum of \(J_f^j/j!\) is \(\cosh J_f\) over the even \(j\), \(\sinh J_f\) over the odd \(j\), and \(\cosh J_f-1\) over the even \(j\ge2\). So \eqref{eq:K} holds with
\[
 M=\prod_{f\in\gamma}\max\Bigl(\frac{\cosh J_f}{\sinh J_f},\ \frac{\sinh J_f}{\cosh J_f-1}\Bigr),
\]
if on the right side we keep only the currents with \(n>0\) on \(\gamma\). This proves \eqref{eq:free2}.

Now let \(m\) be so large that the inequality of Lemma~\ref{le:far} and \eqref{eq:free2} hold for all large \(\Lambda\). The left sides of both inequalities are nondecreasing in \(m\). We multiply them. If \(x\conn y\) in \(B_m\) in \(n_1\) and in \(n_2\), then there are two edge-disjoint paths from \(x\) to \(y\) in \(B_m\) in \(n_1+n_2\). Let \(\Fl_m\) be the maximal number of edge-disjoint paths in \(B_m\). By \eqref{eq:switch} with \(A=\{x,y\}\) and \(f=\1\{\Fl_m(x,y,\cdot)\ge2\}\) we get
\[
 (P_\Lambda^+\otimes P_\Lambda^\free)\bigl(\Fl_m(x,y,n_1+n_2)\ge2\bigr)\ \ge\ c_1c_3 .
\]
The event is local. So \(P^{\free,+}(\Fl(x,y,n)\ge2)\ge c_1c_3\) for \(y=\tau_ty_0\) and infinitely many \(t\). This contradicts Lemma~\ref{le:bridges}(i). Hence there is no edge with \eqref{eq:contra}, and Proposition~\ref{pr:edges} is proved.
\end{proof}

\section{Horizontally invariant Gibbs states}\label{se:gibbs}

\subsection{Gibbs states with the energy of the plus state}

The next proposition is the analogue of a result of Lebowitz \cite{Le}. We give a proof with the random-cluster representation.

\begin{proposition}\label{pr:class}
Assume \textup{(H)}. Let \(\mu\) be a horizontally invariant Gibbs state. Then \(\mu(\sigma_x\sigma_y)\le\bk{\sigma_x\sigma_y}^+\) for every edge \(xy\). If there is equality for every edge, then \(\mu=\lambda\bk\cdot^++(1-\lambda)\bk\cdot^-\) for some \(\lambda\in[0,1]\).
\end{proposition}
\begin{proof}
Let \(\sigma\) have the law \(\mu\). Given \(\sigma\), we open every edge \(e=xy\) with \(\sigma_x=\sigma_y\) with probability \(p_e\), independently, and close the edges with \(\sigma_x\ne\sigma_y\). Let \(\omega\) be the resulting configuration, let \(\mathbf P_\mu\) be the joint law of \((\sigma,\omega)\), and let \(\phi_\mu\) be the law of \(\omega\). Then
\begin{equation}\label{eq:marg}
 \phi_\mu(\omega_e=1)=\tfrac12p_e\bigl(1+\mu(\sigma_x\sigma_y)\bigr).
\end{equation}
Let \(\Lambda\) be finite. We condition on the spins outside \(\Lambda\) and on the edges outside \(\Eb(\Lambda)\). Since \(\mu\) is a Gibbs state, the conditional probability of a configuration \((\sigma,\omega)\) on \(\Lambda\) and \(\Eb(\Lambda)\) is proportional to \(\prod_{e\in\Eb(\Lambda)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\) if \(\sigma\) is constant on the clusters of \(\omega\), and is \(0\) otherwise. This has two consequences. First, the conditional law of \(\omega\) on \(\Eb(\Lambda)\) is \(\phi_\Lambda^1(\,\cdot\mid D)\), where \(D\) is the event that no path of open edges in \(\Eb(\Lambda)\) connects two vertices outside \(\Lambda\) with different spins. This event is decreasing. By positive association the conditional law is dominated by \(\phi^1_\Lambda\). Letting \(\Lambda\uparrow\V\) we get \(\phi_\mu\le\phi^1\). Second, given also \(\omega\), the signs of the clusters that contain no vertex outside \(\Lambda\) are independent and are \(\pm1\) with probability \(\frac12\). Since \(\Lambda\) is arbitrary, the signs of the finite clusters of \(\omega\) are independent and uniform, given \(\omega\) and the signs of the infinite clusters.

If \(\mu=\bk\cdot^+\), then \(\phi_\mu=\phi^1\), as we see by passing to the limit in the same construction for \(\bk\cdot_\Lambda^+\). So \eqref{eq:marg} and \(\phi_\mu\le\phi^1\) imply the first statement. If \(\mu\) and \(\bk\cdot^+\) have the same energy at every edge, then \(\phi_\mu\) and \(\phi^1\) have the same one-edge marginals. Since \(\phi_\mu\le\phi^1\), there is a coupling with \(\omega\le\omega'\), and equality of the marginals gives \(\omega=\omega'\) almost surely. So \(\phi_\mu=\phi^1\).

By Lemma~\ref{le:fk}(ii) the probability that there is an infinite cluster is \(0\) or \(1\) under \(\phi^1\). If it is \(0\), then \(\bk{\sigma_x}^+=\phi^1(x\conn\infty)=0\) for all \(x\), and \(\bk\cdot^+=\bk\cdot^-\) is the only Gibbs state. Suppose that it is \(1\). By Proposition~\ref{pr:perc} the infinite cluster is unique. Let \(s=\pm1\) be its sign. For the plus state \(\phi^1(x\conn\infty)=\bk{\sigma_x}^+=\mathbf E_{\bk\cdot^+}[s\,\1\{x\conn\infty\}]\) for all \(x\), so \(s=1\) almost surely. Hence under the plus state \(\omega\) has the law \(\phi^1\), the infinite cluster has the sign \(+\), and the finite clusters have independent uniform signs. Under \(\mathbf P_\mu\) the same holds for the law of \(\sigma\) given \(\omega\) and \(s=1\). So for bounded measurable \(f\ge0\)
\[
 \mathbf E_\mu\bigl[f(\sigma)\1\{s=1\}\bigr]=\int\phi^1(d\omega)\,\mathbf P_\mu(s=1\mid\omega)\,\bk{f\mid\omega}^+\ \le\ \bk f^+ ,
\]
where \(\bk{f\mid\omega}^+\) is the conditional expectation under the plus state. Let \(\lambda=\mathbf P_\mu(s=1)\). If \(\lambda>0\), then the law of \(\sigma\) under \(\mathbf P_\mu(\,\cdot\mid s=1)\) is horizontally invariant, because \(\mathbf P_\mu\) is and \(s\) does not change under translations, and it has a density with respect to the plus state, which is bounded by \(1/\lambda\). The plus state is ergodic under the horizontal translations. So the two laws agree. In the same way the law of \(\sigma\) given \(s=-1\) is \(\bk\cdot^-\) if \(\lambda<1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:free}]
The free state is a horizontally invariant Gibbs state, and by Proposition~\ref{pr:edges} it has the same energy as the plus state at every edge. By Proposition~\ref{pr:class} it is \(\lambda\bk\cdot^++(1-\lambda)\bk\cdot^-\). It is invariant under the global spin flip, so it is also \((1-\lambda)\bk\cdot^++\lambda\bk\cdot^-\), and the average of the two expressions is \(\frac12(\bk\cdot^++\bk\cdot^-)\). For \(|A|\) even \(\bk{\sigma_A}^+=\bk{\sigma_A}^-\), and for \(|A|\) odd \(\bk{\sigma_A}^\free=0\) and \(\bk{\sigma_A}^-=-\bk{\sigma_A}^+\). This gives the equivalence with the statement on even correlations. The construction in the last proof with \(\mu=\bk\cdot^\free\) gives \(\phi_\mu=\phi^0\), as we see from \(\bk\cdot^\free_\Lambda\) by passing to the limit. So \(\phi^0=\phi^1\).
\end{proof}

\subsection{Proof of Theorem~\ref{th:inv}}

We use the following inequality of Ding, Song and Sun \cite[Corollary~1.3]{DSS}. Let \(G=(V,E)\) be a finite graph with couplings \(J_e\ge0\), \(e\in E\). For magnetic fields \(g:V\to[-\infty,\infty]\) of any sign let \(\bk\cdot_g\) be the expectation for the probability measure on \(\{\pm1\}^V\) that is proportional to \(\exp(\sum_{vw\in E}J_{vw}\sigma_v\sigma_w+\sum_{v\in V}g_v\sigma_v)\), where \(g_v=\pm\infty\) means \(\sigma_v=\pm1\). Then for all \(u,v\in V\)
\begin{equation}\label{eq:dss}
 \bk{\sigma_u\sigma_v}_g-\bk{\sigma_u}_g\bk{\sigma_v}_g\ \le\ \bk{\sigma_u\sigma_v}_0 ,
\end{equation}
where on the right side all fields are \(0\). We need it only for finite fields. The left side is nonnegative by the inequality of Fortuin, Kasteleyn and Ginibre.

We need a lower bound for the energy of a horizontally invariant Gibbs state \(\mu\). It comes from the convexity of the logarithm of the partition function in a box \(\Lambda\) with side \(L\) and height of order \(\log L\). The sides of the box are negligible. By \eqref{eq:dss} and the exponential decay of correlations below \(K_c(d)\), the boundary condition at the top has an effect on every spin at the bottom that is exponentially small in the height.

We give the proof for \(\V=\Z^k\times\N\) and explain the change for \(\Z^k\times\Z\) at the end. Let \(o\) be an orbit of edges under the horizontal translations. We show that \(\mu(\sigma_e)=\bk{\sigma_e}^+\) for \(e\in o\), where \(\sigma_e=\sigma_x\sigma_y\) for \(e=xy\). Then Theorem~\ref{th:inv} follows from Proposition~\ref{pr:class}. Let \(J_o\) be the coupling of the edges in \(o\), and let \(0<u<J_o\). For \(0\le s\le u\) let \(J-s\1_o\) be the couplings in which \(J_o\) is replaced by \(J_o-s\) for all edges in \(o\).

Let \(D=\{1,\dots,L\}^k\) and \(\Lambda=D\times\{0,\dots,M\}\) with \(M=\lceil C_0\log L\rceil\), where \(C_0\) will be chosen below. Let \(N=|o\cap E(\Lambda)|\). For \(L\) large \(N\ge c|D|\) with \(c>0\). For a configuration \(\eta\) outside \(\Lambda\) let \(Z^\eta(s)\) be the partition function in \(\Lambda\) with boundary condition \(\eta\), with the couplings \(J-s\1_o\) on \(E(\Lambda)\) and \(J\) on \(\Eb(\Lambda)\setminus E(\Lambda)\). Then \(-\frac{d}{ds}\log Z^\eta(s)=\sum_{e\in o\cap E(\Lambda)}\bk{\sigma_e}^\eta_{\Lambda,s}\), and this is nonincreasing in \(s\), because the second derivative of \(\log Z^\eta\) is a variance. So
\begin{equation}\label{eq:convex}
 \sum_{e\in o\cap E(\Lambda)}\bk{\sigma_e}^\eta_{\Lambda,0}\ \ge\ \frac1u\bigl(\log Z^\eta(0)-\log Z^\eta(u)\bigr).
\end{equation}

\emph{The sides.} Let \(\tilde Z^\eta(s)\) be the partition function without the edges between \(\Lambda\) and vertices outside \(\Lambda\) with height at most \(M\). There are \(O(L^{k-1}M)\) of these edges, and the couplings are bounded, since they are at most \(K\) for all edges above height \(h_0\) and take finitely many values below. So \(|\log Z^\eta(s)-\log\tilde Z^\eta(s)|=O(L^{k-1}\log L)=o(|D|)\), uniformly in \(\eta\) and \(s\). Now only the boundary spins \(\eta_x\), \(x\in D\times\{M+1\}\), have an influence. We write \(\bk\cdot^{\eta}_{s}\) for the corresponding expectation, and \(\bk\cdot^{\free}_{s}\) for the one without boundary spins, which is the expectation with free boundary conditions in \(\Lambda\).

\emph{The top.} We claim that
\begin{equation}\label{eq:top}
 \varepsilon_L=\sup_{\eta}\ \sup_{0\le s\le u}\ \max_{e\in o\cap E(\Lambda)}\bigl|\bk{\sigma_e}^\eta_s-\bk{\sigma_e}^\free_s\bigr|\ \longrightarrow\ 0\qquad(L\to\infty).
\end{equation}
Let \(m=\lfloor M/2\rfloor\). We take \(L\) so large that \(m>h_0+1\) and that all edges in \(o\) have both ends at heights at most \(m\). Let \(\Lambda'=D\times\{0,\dots,m\}\) and \(\Lambda''=D\times\{m+1,\dots,M\}\). All couplings of edges with an end in \(\Lambda''\) are at most \(K\). For \(\zeta\in[-1,1]^D\) and \(a\in\{0,1\}\) let
\[
 Z''_a(\zeta)=\sum_{\sigma\in\{\pm1\}^{\Lambda''}}\exp\Bigl(\sum_{vw\in E(\Lambda'')}J_{vw}\sigma_v\sigma_w+J'\sum_{x\in D}\zeta_x\sigma_{(x,m+1)}+aJ''\sum_{x\in D}\eta_{(x,M+1)}\sigma_{(x,M)}\Bigr),
\]
where \(J',J''\le K\) are the couplings of the vertical edges between the heights \(m,m+1\) and \(M,M+1\). Let \(r(\zeta)=\log Z''_1(\zeta)-\log Z''_0(\zeta)\). By summation over the spins in \(\Lambda''\) we see that the law of \((\sigma_v)_{v\in\Lambda'}\) under \(\bk\cdot_s^\eta\) has a density with respect to its law under \(\bk\cdot^\free_s\), and that this density is proportional to \(e^{r(\zeta)}\) with \(\zeta_x=\sigma_{(x,m)}\). Let \(\operatorname{osc}r=\max r-\min r\) over \(\{\pm1\}^D\). Then the density is between \(e^{-\operatorname{osc}r}\) and \(e^{\operatorname{osc}r}\), and \(\varepsilon_L\le\sup_\eta(e^{\operatorname{osc}r}-1)\). We have
\[
 \frac{\partial r}{\partial\zeta_x}=J'\bigl(\bk{\sigma_{(x,m+1)}}_1-\bk{\sigma_{(x,m+1)}}_0\bigr),
\]
where \(\bk\cdot_a\) is the expectation in \(\Lambda''\) with the weights in \(Z''_a(\zeta)\), now for all real \(a\in[0,1]\). The derivative of \(\bk{\sigma_{(x,m+1)}}_a\) with respect to \(a\) is \(J''\sum_{y\in D}\eta_{(y,M+1)}\bigl(\bk{\sigma_{(x,m+1)}\sigma_{(y,M)}}_a-\bk{\sigma_{(x,m+1)}}_a\bk{\sigma_{(y,M)}}_a\bigr)\). The measure \(\bk\cdot_a\) is an Ising measure on the finite graph \((\Lambda'',E(\Lambda''))\) with fields \(J'\zeta_x\) at \((x,m+1)\) and \(aJ''\eta_{(x,M+1)}\) at \((x,M)\), and without other fields. So by \eqref{eq:dss} the absolute value of this derivative is at most \(K\sum_{y\in D}\bk{\sigma_{(x,m+1)}\sigma_{(y,M)}}^\free_{\Lambda''}\). By GKS the last correlation is at most the correlation of the homogeneous model on \(\Z^d\) with coupling \(K<K_c(d)\), which is at most \(Ce^{-c'(M-m-1)}\) with \(c'>0\) \cite{ABF,DCT}. So
\[
 \operatorname{osc}r\ \le\ 2|D|\cdot K\cdot K\,|D|\,Ce^{-c'(M-m-1)}\ \le\ C'L^{2k}e^{-c'M/2}.
\]
We choose \(C_0>4k/c'\). Then \(\operatorname{osc}r\to0\) uniformly in \(\eta\), and \eqref{eq:top} follows.

\emph{Conclusion.} By the estimate for the sides and by \eqref{eq:top} the right side of \eqref{eq:convex} is, uniformly in \(\eta\), at least
\begin{align*}
 \frac1u\bigl(\log\tilde Z^\eta(0)-\log\tilde Z^\eta(u)\bigr)-\frac{o(|D|)}u&=\frac1u\int_0^u\sum_{e\in o\cap E(\Lambda)}\bk{\sigma_e}^\eta_s\,ds-\frac{o(|D|)}u\\
 &\ge\frac1u\int_0^u\sum_{e\in o\cap E(\Lambda)}\bk{\sigma_e}_s^\free\,ds-N\varepsilon_L-\frac{o(|D|)}u .
\end{align*}
We integrate \eqref{eq:convex} over \(\eta\) with respect to \(\mu\). Since \(\mu\) is a Gibbs state and horizontally invariant, the left side becomes \(N\mu(\sigma_e)\), \(e\in o\). We divide by \(N\) and let \(L\to\infty\) with \(u\) fixed. By \eqref{eq:gks} the average of \(\bk{\sigma_e}^\free_s\) over \(e\in o\cap E(\Lambda)\) converges to the correlation \(\bk{\sigma_e}^\free_{J-s\1_o}\) of the free state on \(\V\), since all but a small fraction of the edges in \(o\cap E(\Lambda)\) are far from the sides of \(\Lambda\) and from its top. So
\[
 \mu(\sigma_e)\ \ge\ \frac1u\int_0^u\bk{\sigma_e}^\free_{J-s\1_o}\,ds .
\]
As \(u\downarrow0\), the right side has a lower limit that is at least \(\bk{\sigma_e}^\free_J\), because by \eqref{eq:gks} the free correlations are suprema of continuous functions of the couplings. By Theorem~\ref{th:free} and Proposition~\ref{pr:class} we get \(\bk{\sigma_e}^+=\bk{\sigma_e}^\free\le\mu(\sigma_e)\le\bk{\sigma_e}^+\).

If \(\V=\Z^k\times\Z\), then we take \(\Lambda=D\times\{-M,\dots,M\}\) and \(\Lambda'=D\times\{-m,\dots,m\}\). The set \(\Lambda\setminus\Lambda'\) has two parts, which do not interact given the spins in \(\Lambda'\). So the density is proportional to a product of two factors, which are estimated in the same way. This completes the proof of Theorem~\ref{th:inv}.\qed

\section{Continuity}

\begin{proof}[Proof of Theorem~\ref{th:cont}]
For every finite \(\Lambda\) the correlations \(\bk{\sigma_A}^\free_{\Lambda}\) and \(\bk{\sigma_A}^+_\Lambda\) are continuous functions of finitely many couplings. By \eqref{eq:gks}
\[
 \liminf_n\bk{\sigma_A}^\free_{J^{(n)}}\ge\sup_\Lambda\bk{\sigma_A}^\free_{\Lambda,J}=\bk{\sigma_A}^\free_J,\qquad \limsup_n\bk{\sigma_A}^+_{J^{(n)}}\le\inf_\Lambda\bk{\sigma_A}^+_{\Lambda,J}=\bk{\sigma_A}^+_J .
\]
We have \(\bk{\sigma_A}^\free_{J^{(n)}}\le\bk{\sigma_A}^+_{J^{(n)}}\), and \(\bk{\sigma_A}_J^\free=\bk{\sigma_A}_J^+\) by Theorem~\ref{th:free}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mag}]
We write \(\phi_n=\phi^1_{J^{(n)}}\) and \(\phi=\phi^1_J\). First we show that \(\phi_n(A)\to\phi(A)\) for every local event \(A\). It is enough to consider increasing \(A\). For finite \(\Lambda\) we have \(\phi^0_{\Lambda,J^{(n)}}(A)\le\phi^0_{J^{(n)}}(A)\le\phi_n(A)\le\phi^1_{\Lambda,J^{(n)}}(A)\). The first and the last expression converge to \(\phi^0_{\Lambda,J}(A)\) and \(\phi^1_{\Lambda,J}(A)\) as \(n\to\infty\). As \(\Lambda\uparrow\V\) these converge to \(\phi^0_J(A)\) and \(\phi^1_J(A)\), which are equal by Theorem~\ref{th:free}.

Fix \(x\in\V\) and \(\varepsilon>0\). Under \(\phi^1_{J'}\) there is an infinite cluster with positive probability, so almost surely by Lemma~\ref{le:fk}(ii). We choose \(R\) such that \(\phi^1_{J'}(B_R\conn\infty)\ge1-\varepsilon\). The random-cluster measures are increasing in the couplings, so \(\phi_n(B_R\conn\infty)\ge1-\varepsilon\) for all \(n\). For \(m>R\) and \(y\in B_R\) let \(Y_m(y)\) be the event that \(x\conn\bd B_m\) and \(y\conn\bd B_m\), but \(x\nconn y\) in \(B_m\). If \(x\conn\bd B_m\) and \(B_R\conn\infty\), and if none of the events \(Y_m(y)\), \(y\in B_R\), occurs, then \(x\) is connected to a vertex \(y\in B_R\) in an infinite cluster, so \(x\conn\infty\). Hence
\[
 \phi_n(x\conn\infty)\ \ge\ \phi_n(x\conn\bd B_m)-\varepsilon-\sum_{y\in B_R}\phi_n(Y_m(y)) .
\]
Let \(n\to\infty\). The events on the right are local. So the lower limit of the left side is at least \(\phi(x\conn\bd B_m)-\varepsilon-\sum_y\phi(Y_m(y))\). As \(m\to\infty\), \(Y_m(y)\) decreases to the event that \(x\) and \(y\) are in different infinite clusters, which has probability \(0\) under \(\phi\) by Proposition~\ref{pr:perc}. So \(\liminf_n\phi_n(x\conn\infty)\ge\phi(x\conn\infty)-\varepsilon\). With Lemma~\ref{le:fk}(i), which holds for all couplings, \(\liminf_n\bk{\sigma_x}^+_{J^{(n)}}\ge\bk{\sigma_x}_J^+\). The upper limit is at most \(\bk{\sigma_x}^+_J\) by \eqref{eq:gks}, as in the last proof.

Now let \(\nu\) be a weak limit point of the states \(\bk\cdot^+_{J^{(n)}}\). For an increasing local function \(f\) and finite \(\Lambda\) we have \(\bk f^+_{J^{(n)}}\le\bk f_{\Lambda,J^{(n)}}^+\to\bk f_{\Lambda,J}^+\), so \(\nu(f)\le\bk f^+_J\). So \(\nu\) is stochastically dominated by \(\bk\cdot_J^+\), and it has the same expectations \(\nu(\sigma_x)=\bk{\sigma_x}^+_J\). As in the proof of Proposition~\ref{pr:class} this implies \(\nu=\bk\cdot^+_J\).
\end{proof}

The parts of Section~2 that are used in this proof for \(J^{(n)}\), namely the existence of the limits, the inequalities for increasing events and Lemma~\ref{le:fk}(i), do not need horizontal invariance.

\begin{proof}[Proof of Corollary~\ref{co:semi}]
The semi-infinite model satisfies (H) for all \(J,K>0\), with \(\cH=\{1,2,\dots\}\) and \(\delta=K\). So (i) follows from Theorems~\ref{th:free} and~\ref{th:cont}, and (iv) from Theorem~\ref{th:inv}.

(ii) Let \(E_L\) be the set of the edges in \(E(\Lambda_L)\) that are in the bottom layer. The logarithm of the ratio is
\[
 \int_K^J\sum_{e\in E_L}\bk{\sigma_e}^\#_{\Lambda_L;s,K}\,ds+O(L^{k-1}).
\]
The error term comes, for \(\#=+\), from the edges in the bottom layer that lead out of \(\Lambda_L\). By \eqref{eq:gks} and dominated convergence the integral divided by \(L^k\) converges to \(\int_K^Jk\bk{\sigma_0\sigma_{x_1}}^\#_{s,K}\,ds\). Here we used that all horizontal directions are equivalent. By (i) the integrand is the same for both boundary conditions and is continuous in \((s,K)\).

(iii) Let \(\cO\) be the set of the \((J,K)\in(0,\infty)^2\) with \(\bk{\sigma_0}_{J,K}^+>0\). By GKS, if \((J,K)\in\cO\), \(J_1\ge J\) and \(K_1\ge K\), then \((J_1,K_1)\in\cO\). Since all couplings are positive, the magnetization is positive either at all vertices or at none. If \((J,K)\notin\cO\), then continuity at \((J,K)\) follows from \(\limsup_n\bk{\sigma_x}^+_{J_n,K_n}\le\bk{\sigma_x}^+_{J,K}=0\). If \((J,K)\in\cO\) and there is \((J',K')\in\cO\) with \(J'<J\) and \(K'<K\), then \(J_n\ge J'\) and \(K_n\ge K'\) for large \(n\) if \((J_n,K_n)\to(J,K)\), and continuity follows from Theorem~\ref{th:mag}. So it is enough to find such \((J',K')\) for every \((J,K)\in\cO\) that is not in \(L_1\cup\{P\}\cup L_2\). If \(K<K_c(d)\), then \(J>J_c(K)\), and since \(J_c\) is continuous at \(K\) by \cite[Theorem~1.1]{GLMX}, there is \(K'<K\) with \(J_c(K')<J\). We take \(J'\) between \(J_c(K')\) and \(J\). If \(K=K_c(d)\), then \(J>J_{sp}\), and by the definition of \(J_{sp}\) there is again \(K'<K_c(d)\) with \(J_c(K')<J\). If \(K>K_c(d)\), then we take any \(K'\in(K_c(d),K)\) and \(J'\in(0,J)\). For \(K'>K_c(d)\) the surface magnetization is positive for all \(J'>0\), see \cite[Section~4.5]{GLMX}, where this is quoted from \cite{FP1}.

Now let \((J,K)\in L_1\cup\{P\}\cup L_2\). If \(J'<J\) and \(K'<K\), then \(K'<K_c(d)\) and \(J'<J_c(K')\), because \(J_c\) is nonincreasing. So the magnetization is \(0\) at \((J',K')\), and it can be continuous at \((J,K)\) only if it is \(0\) there. We saw above that this is also sufficient. If \(K=K_c(d)\) and \(J<J_c(K_c(d))\), then the magnetization is \(0\) by the definition of \(J_c\). All \(J\le K_c(d)\) are of this kind, because \(K_c(d)<J_c(K_c(d))\) by \cite[(3.27)]{GLMX}. For \(J\le K_c(d)\) one can also use GKS and compare with the homogeneous model on \(\Z^d\) with coupling \(K_c(d)\), whose magnetization is \(0\) by \cite{ADS}.
\end{proof}

For \(K<K_c(d)\) and \(J>J_c(K)\) the proof of (iii) uses the continuity of \(J_c\) from the preprint \cite{GLMX}. The remark on \(J\le K_c(d)\) uses their (3.27), which can be replaced by the comparison with \(\Z^d\). For the extraordinary line \(L_3\) it does not use the results of \cite{GLMX}.

\section{The lower bound on the horizontal couplings}\label{se:sharp}

Let \(\V=\Z^k\times\N\). Let the vertical edges between the heights \(h\) and \(h+1\) have the coupling \(v_h>0\), and the horizontal edges at height \(h\) the coupling \(j_h>0\), where
\[
 \sum_{h\ge0}e^{-2v_h}<\infty,\qquad S=\sum_{h\ge0}j_h<\infty .
\]
If \(k\ge2\) we assume in addition that \(S<K_c(k)\). The couplings are positive and horizontally invariant, but \(j_h\to0\), so (H) does not hold.

\begin{proposition}
In this model \(\lim_{|x|\to\infty}\bk{\sigma_{(0,0)}\sigma_{(x,0)}}^\free=0\), but \(\bk{\sigma_{(0,0)}\sigma_{(x,0)}}^+\) is bounded below by a positive constant. So the free state is not \(\frac12(\bk\cdot^++\bk\cdot^-)\).
\end{proposition}
\begin{proof}
By GKS \(\bk{\sigma_{(x,0)}}^+\) does not increase if we remove all horizontal edges. Then the vertex \((x,0)\) is the end of a one-dimensional chain, and its magnetization with plus boundary condition at height \(M+1\) is \(\prod_{h=0}^M\tanh v_h\). Since \(1-\tanh v_h\le2e^{-2v_h}\) is summable and \(v_h>0\), the infinite product \(\varrho=\prod_{h\ge0}\tanh v_h\) is positive. By GKS \(\bk{\sigma_{(0,0)}\sigma_{(x,0)}}^+\ge\bk{\sigma_{(0,0)}}^+\bk{\sigma_{(x,0)}}^+\ge\varrho^2\).

For the free state in a box \(D\times\{0,\dots,M\}\) the correlation does not decrease if we let all vertical couplings tend to infinity. Then all spins in a column are equal, and we get the Ising model on \(D\) with free boundary conditions and coupling \(\sum_{h\le M}j_h\le S\). So \(\bk{\sigma_{(0,0)}\sigma_{(x,0)}}^\free\) is at most the correlation of \(0\) and \(x\) in the Ising model on \(\Z^k\) with coupling \(S\), which tends to \(0\) as \(|x|\to\infty\), because \(k=1\) or \(S<K_c(k)\).
\end{proof}

\appendix
\section{The number of ends}

We prove the second statement of Proposition~\ref{pr:perc}. The argument is that of \cite[Section~2]{U}, where it is used to exclude three infinite clusters.

Let \(\eta\) be the random graph that consists of all vertices of \(\V\) and the open edges. For finite \(W\subset\V\) let \(\eta\setminus W\) be the graph \(\eta\) without the vertices in \(W\) and the edges at these vertices. Two disjoint sets are adjacent in a graph if one of its edges joins them. A finite set \(F\) that is connected in \(\V\) is \emph{open} if all edges in \(E(F)\) are open, and \emph{opening} \(F\) means opening all these edges. This does not change \(\eta\setminus F\). We call \(F\) a \emph{trifurcation set} of \(\eta\) if it is open and \(C\setminus F\) has at least three infinite components, where \(C\) is the cluster that contains \(F\). We use the same words for \(\eta\setminus W\). The next two lemmas hold for every subgraph \(\eta\) of \(\V\).

\begin{lemma}\label{le:tree}
Let \(F_1,\dots,F_r\) be pairwise disjoint trifurcation sets of \(\eta\) with union \(Q\). Then \(\eta\setminus Q\) has at least \(r\) infinite clusters that are adjacent to \(Q\) in \(\eta\).
\end{lemma}
\begin{proof}
Let \(H\) be the finite graph whose nodes are \(F_1,\dots,F_r\) and the clusters of \(\eta\setminus Q\) that are adjacent to \(Q\) in \(\eta\), where two nodes are joined if they are adjacent in \(\eta\). Let \(I\) be the set of the nodes that are infinite clusters. Fix \(i\), let \(C\) be the cluster of \(\eta\) that contains \(F_i\), and let \(K_1,K_2,K_3\) be infinite components of \(C\setminus F_i\). Let \(K'_s\) be an infinite component of \(K_s\setminus Q\). It is a cluster of \(\eta\setminus Q\), and it is adjacent to \(K_s\cap Q\), or to \(F_i\) if \(K_s\cap Q=\emptyset\). So \(K'_s\in I\), and \(K'_s\) is in the component \(H_i\) of \(H\) that contains \(F_i\). The sets \(F_j\) are connected in \(\eta\), so a path in \(H\) that avoids \(F_i\) gives a connected subset of \(\eta\setminus F_i\). Hence \(K_1',K'_2,K'_3\) are in different components of \(H_i\) without the node \(F_i\).

Let \(T\) be a spanning tree of \(H_i\), and let \(T'\) be the smallest subtree of \(T\) that contains \(I\cap H_i\). At least three components of \(T\) without the node \(F_i\) contain elements of \(I\), so \(F_i\) is in \(T'\) and has degree at least \(3\) there. This holds for every \(F_j\) in \(H_i\). All leaves of \(T'\) are in \(I\), and the number of leaves is \(2\) plus the sum of \(\deg-2\) over the other nodes. So \(H_i\) contains at least as many elements of \(I\) as sets \(F_j\). We sum over the components of \(H\) that contain some \(F_j\).
\end{proof}

\begin{lemma}\label{le:more}
Let \(Q\subset W\) be finite. The number of infinite clusters of \(\eta\setminus W\) that are adjacent to \(W\) in \(\V\) is not smaller than the number of infinite clusters of \(\eta\setminus Q\) that are adjacent to \(Q\) in \(\eta\).
\end{lemma}
\begin{proof}
Let \(C\) be an infinite cluster of \(\eta\setminus Q\) that is adjacent to \(Q\), and let \(C'\) be an infinite component of \(C\setminus W\). It is a cluster of \(\eta\setminus W\), and it is adjacent to \(C\cap W\), or to \(Q\) if \(C\cap W=\emptyset\). Different \(C\) give different \(C'\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:perc}, second statement]
Let \(p_F\) be the conditional probability that \(F\) is open, given the edges that are not in \(E(F)\). By opening the edges of \(E(F)\) one after the other we see that \(p_F\ge\prod_{e\in E(F)}c_e>0\). For the cubes \(\{0,\dots,q-1\}^k\times\{h\}\) and their translates with \(h\in\cH\) this gives \(p_F\ge\delta_q\) with \(\delta_q>0\) that does not depend on \(h\).

Suppose that with positive probability there is an infinite cluster with more than two ends. Then there is an \(\ell\) such that with positive probability a cluster \(C\) meets \(B=B_\ell\) and \(C\setminus B\) has at least three infinite components. Indeed, if this holds for a finite set \(F\subset B\) in place of \(B\), then it holds for \(B\), since every infinite component of \(C\setminus F\) still contains an infinite component of \(C\setminus B\). If we then open \(B\), it becomes a trifurcation set. The event that \(B\) is a trifurcation set after it is opened does not depend on the edges in \(E(B)\). Since \(p_B>0\), the probability \(c_0\) that \(B\) is a trifurcation set is positive.

\emph{Step 1.} The boxes \(\tau_xB\) with \(x\in(2\ell+1)\Z^k\) are pairwise disjoint. For a multiple \(R\) of \(2\ell+1\) let \(W\) be the union of those with \(x\in[-R,R]^k\), and let \(D=\{-R-\ell-1,\dots,R+\ell+1\}^k\). Let \(\kappa\) be the number of infinite clusters of \(\eta\setminus W\) that are adjacent to \(W\) in \(\V\). By Lemmas~\ref{le:tree} and~\ref{le:more} \(\kappa\) is at least the number of these boxes that are trifurcation sets. So \(\E\kappa\ge c|D|\) for large \(R\), with \(c=c_0/(2(2\ell+1)^k)\). Below, \(o(|D|)\) is for \(R\to\infty\) with all other parameters fixed.

\emph{Step 2.} We choose levels \(H_1,H_2,\dots\). If \(\V=\Z^k\times\N\) let \(H_j=\{h_j\}\) with \(\ell<h_1<h_2<\dots\) in \(\cH\), and \(\Sigma_j=\{0,\dots,h_j\}\). If \(\V=\Z^k\times\Z\) let \(H_j=\{h_j^-,h_j^+\}\) with \(\ell<h_1^+<h_2^+<\dots\) and \(-\ell>h_1^->h_2^->\dots\) in \(\cH\), and \(\Sigma_j=\{h_j^-,\dots,h_j^+\}\). A cluster that is counted by \(\kappa\) has a vertex in \(D\times\Sigma_j\) and is infinite. So it contains a vertex of \(D\times H_j\), or a vertex of \(D\times\Sigma_j\) that has a neighbour outside \(D\times\Z\). There are \(o(|D|)\) vertices of the second kind. Hence at least \(\kappa-o(|D|)\) different infinite clusters of \(\eta\setminus W\) meet \(D\times H_j\).

\emph{Step 3.} Choose \(q\) with \(4q^{-k}\le c/2\). Let \(\cT_j\) be a family of pairwise disjoint cubes \(\tau_x(\{0,\dots,q-1\}^k\times\{h\})\subset D\times H_j\), \(h\in H_j\), that covers all but \(o(|D|)\) vertices of \(D\times H_j\). It has at most \(2q^{-k}|D|\) elements. For \(Q\in\cT_j\) let \(a_Q\) be the number of infinite clusters of \(\eta\setminus W\) that meet \(Q\). Then \(a_Q\le q^k\), and by Step~2
\[
 q^k\,|\{Q\in\cT_j:a_Q\ge3\}|\ \ge\ \sum_{Q\in\cT_j}(a_Q-2)\ \ge\ \kappa-4q^{-k}|D|-o(|D|).
\]
So \(\sum_{Q\in\cT_j}\Prob(a_Q\ge3)\ge q^{-k}(\frac c2|D|-o(|D|))\). The cubes \(Q\) are disjoint from \(W\). If \(a_Q\ge3\), then \(Q\) is a trifurcation set of \(\eta\setminus W\) after it is opened, because each of three infinite clusters that meet \(Q\) has an infinite component after the removal of \(Q\), and this component is adjacent to \(Q\). The event that \(Q\) is a trifurcation set of \(\eta\setminus W\) after it is opened does not depend on the edges in \(E(Q)\). So \(Q\) is a trifurcation set of \(\eta\setminus W\) with probability at least \(\delta_q\Prob(a_Q\ge3)\). The number \(\rho_j\) of the \(Q\in\cT_j\) with this property therefore satisfies \(\E\rho_j\ge\delta_qq^{-k}(\frac c2|D|-o(|D|))\).

\emph{Step 4.} Let \(r\ge1\). We apply Lemma~\ref{le:tree} to \(\eta\setminus W\) and to all trifurcation sets in \(\cT_1\cup\dots\cup\cT_r\), with union \(Q\). So \((\eta\setminus W)\setminus Q\) has at least \(\rho_1+\dots+\rho_r\) infinite clusters that are adjacent to \(Q\). Each of them has a vertex in the finite set of all vertices at distance at most \(1\) from \(D\times\Sigma_r\). Since it is infinite, it contains a vertex of this set that has a neighbour outside the set. There are at most \(2|D|+o(|D|)\) such vertices. So \(\E(\rho_1+\dots+\rho_r)\le2|D|+o(|D|)\), and as \(R\to\infty\) we get \(r\,\delta_qq^{-k}c/2\le2\). This is false for large \(r\), since \(c\), \(q\) and \(\delta_q\) do not depend on \(r\).
\end{proof}

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}